\documentclass[a4paper,11pt]{article}
\usepackage[margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\author{Ayu Tukimiya}
\hypersetup{pdfauthor={Ayu Tukimiya},pdftitle={Single-Defect Connectivity of Triangle Decompositions: From Latin Squares to a Counterexample for Three-Way Tables with Positive Margins},pdflang={en}}
\newcommand{\dd}{\delta}
\newcommand{\Om}{\Omega}
\newcommand{\Z}{\mathbb Z}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\begin{document}
\begin{center}
{\Large\bfseries Single-Defect Connectivity of Triangle Decompositions}\\[.4em]
{\large From Latin Squares to a Counterexample\\[.1em]for Three-Way Tables with Positive Margins}\\[.45em]
{\large Ayu Tukimiya}\quad{\small December 2026}
\end{center}

\begin{abstract}
Two triangle decompositions of a complete tripartite graph cover each
edge the same prescribed number of times. Can we pass from one to the
other by exchanging four triangles for four others if at most one
triangle at a time may have coefficient $-1$?

We put the Latin square theorem of Jacobson and Matthews, Cameron's
extension, and connectivity of three-way tables in this common framework.
For equal part sizes, one defect suffices when every edge is covered
once or, more generally, when all edges have the same positive
multiplicity. On the same graph, connectivity can fail if the
multiplicities vary, even when every edge is covered.

Our main theorem concerns three-way contingency tables. We construct
two nonnegative integer tables with identical, strictly positive
two-way margins for which every basic-move path incurs total deficit
at least two. We verify a $24\times24\times36$ example in Lean 4 and
derive a $72\times72\times72$ example. A basic-move sampler allowing
only one negative unit cannot reach every table, regardless of its
proposal probabilities.
\end{abstract}

\section{Single-defect connectivity of three-way tables}
\subsection{The question and the main result}
Let $X$ be a nonnegative integer array of size $I\times J\times K$.
Its \emph{two-way margins} are obtained by fixing two indices and
summing over the third,
\[
 M_{ij}=\sum_k X_{ijk},\qquad P_{ik}=\sum_j X_{ijk},\qquad
 Q_{jk}=\sum_i X_{ijk}.
\]
For conditional inference we may wish to estimate the probability of a
statistic at least as extreme as the observed value. When enumeration
is impractical, a Markov chain can propose local updates.

Choose two distinct indices on each axis and label them locally by
$0,1$. A \emph{basic move} changes just the resulting eight cells by
\[
 \Delta X_{uvw}=\varepsilon(-1)^{u+v+w},
 \qquad u,v,w\in\{0,1\},\quad \varepsilon\in\{-1,1\}.
\]
Fixing any two coordinates leaves two opposite increments. Hence every
move preserves all three margins.

Some pairs of tables cannot be joined by basic moves through nonnegative
tables alone. One approach allows negative intermediate entries and
records samples on visits to nonnegative tables \cite[Section 4]{update}.
For general linear constraints there is no uniform bound on the
relaxation needed \cite[Theorem 4.3]{update}. Here we ask how many cells
must be negative at once when the entrywise lower bound is $-1$.
A sampler can target a single defect directly (Section~6).

For a signed integer table $Z$, define its \emph{total deficit} by
$\dd(Z)=\sum_{ijk}\max(0,-Z_{ijk})$. Thus $\dd(Z)\le1$ permits either
a nonnegative table or exactly one entry equal to $-1$ with all others
nonnegative.

\medskip\noindent\textbf{Question.}
Suppose every entry of $M,P,Q$ is positive. Can any two nonnegative
integer tables with these margins be joined by a finite sequence of
basic moves with $\dd(Z)\le1$ throughout? We call this property
\emph{single-defect connectivity}.

\begin{theorem}\label{thm:main}
There are two nonnegative integer tables $X,Y$ of size
$24\times24\times36$ with identical, strictly positive two-way margins
such that every basic-move path from $X$ to $Y$ visits a table $Z$ with
$\dd(Z)\ge2$. The common margins include entries of both 36 and 24.
\end{theorem}

\subsection{The result of Jacobson and Matthews}
A \emph{Latin square} of order $n$ is an $n\times n$ array in which
each of $n$ symbols occurs exactly once in each row and each column.
How can one transform one such square into another by changing only
two rows and two columns at a time?

Choose two rows, two columns and two symbols $a,b$. On the main diagonal
of the selected rectangle subtract $a$ and add $b$. Make the opposite
change on the other diagonal. Applying this rule to the upper left
rectangle gives
\[
\begin{array}{c|ccc}
 &1&2&3\\\hline
1&a&b&c\\2&b&c&a\\3&c&a&b
\end{array}
\quad\xrightarrow{\quad
\begin{smallmatrix} b-a & a-b\\ a-b & b-a\end{smallmatrix}\quad}
\quad
\begin{array}{c|ccc}
 &1&2&3\\\hline
1&b&a&c\\2&a&b+c-a&a\\3&c&a&b
\end{array}
\]
Here a formal sum records the counts of the symbols. Position $(2,2)$
originally contained $c$, so subtracting $a$ produces a count of $-1$
for $a$. Yet the second row still sums to $a+(b+c-a)+a=a+b+c$.
The operation preserves the total count in every position and all
symbol counts in each row and column.

\medskip\noindent\textbf{Jacobson--Matthews theorem \cite{jm}
(form used here).} Any two Latin squares on the same row, column and
symbol sets are connected by a sequence of these operations. At any
time at most one symbol count in one position may be negative, and its
value must then be $-1$.

\subsection{What is a triangle decomposition?}
Take disjoint sets $R,C,S$ of sizes $I,J,K$. Join two vertices exactly
when they belong to different sets. The resulting \emph{complete
tripartite graph} $K_{I,J,K}$ has one triangle for each choice of
$r_i\in R,c_j\in C,s_k\in S$.

Assign a positive integer $\mu_e$ to each edge $e$. A \emph{triangle
decomposition} is a multiset of triangles in which each edge $e$ occurs
exactly $\mu_e$ times. Equivalently, replace $e$ by $\mu_e$ parallel
edges, partition all edges into triangles, and forget the identities
of parallel copies. In Figure~\ref{fig:decomp}, the top left entry $a$
selects triangle $r_1c_1a$. The four entries together cover all twelve
edges once.
\begin{center}
\refstepcounter{figure}\label{fig:decomp}
\begin{tikzpicture}[font=\small, line join=round]
\definecolor{sea}{RGB}{0,106,112}
\definecolor{rust}{RGB}{164,65,24}
\definecolor{plum}{RGB}{107,66,145}
\definecolor{inkblue}{RGB}{31,82,153}
\foreach \x/\y/\sym/\col in {0/1/a/inkblue,1/1/b/sea,0/0/b/rust,1/0/a/plum}{
  \fill[\col!17] (\x,\y) rectangle ++(1,1);
  \node[text=\col] at (\x+.5,\y+.5) {$\boldsymbol{\sym}$};
}
\draw (0,0) grid (2,2);
\foreach \i in {1,2}{
  \node at (\i-.5,2.3) {$c_{\i}$};
  \node at (-.32,2.5-\i) {$r_{\i}$};
}
\draw[->,thick] (2.4,1) -- (3.45,1);
\begin{scope}[shift={(6,-.2)},yscale=1.12]
\coordinate (R) at (-2,0); \coordinate (C) at (2,0);
\coordinate (B) at (0,2.95); \coordinate (A) at (0,.53);
\coordinate (D) at (-.56,1.3); \coordinate (E) at (.56,1.3);
\foreach \u/\v/\w/\col in {R/C/A/inkblue,R/D/B/sea,C/B/E/rust,D/E/A/plum}{
  \draw[draw=\col,fill=\col!17,line width=.85pt] (\u)--(\v)--(\w)--cycle;
}
\foreach \v/\name/\pos in {R/r_1/below,C/c_1/below,B/b/above,A/a/below,D/c_2/above right,E/r_2/above left}{
  \fill (\v) circle (1.6pt) node[\pos,inner sep=2pt] {$\name$};
}
\end{scope}
\foreach \y/\txt/\col in {2.05/r_1c_1a/inkblue,1.45/r_1c_2b/sea,.85/r_2c_1b/rust,.25/r_2c_2a/plum}{
  \draw[draw=\col,fill=\col!17] (8.6,\y) rectangle ++(.28,.28);
  \node[right] at (9,\y+.14) {$\txt$};
}
\end{tikzpicture}\\[-.2em]
{\small Figure~\thefigure. A Latin square of order two and its decomposition of $K_{2,2,2}$. Colors match entries to triangles.}
\end{center}

Choose two vertices in each part. An \emph{exchange} increases the
counts of four of the eight triangles by one and decreases the other
four by one, preserving every edge count. Along a path we may allow
a single triangle to have coefficient $-1$.

\newpage
\subsection{Latin squares as triangle decompositions}
Let $R,C,S$ index the rows, columns and symbols of a Latin square.
Can we recover the square from the uncolored list of triangles in
Figure~\ref{fig:decomp}? For each symbol $k$ in position $(i,j)$
select $r_i c_j s_k$, writing $a,b$ for $s_a,s_b$ in the figure.
The three edges of this triangle record three different conditions.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Edge & Its coverage counts\\
\midrule
$r_i c_j$ & All symbols in position $(i,j)$\\
$r_i s_k$ & Occurrences of $k$ in row $i$\\
$c_j s_k$ & Occurrences of $k$ in column $j$\\
\bottomrule
\end{tabular}
\end{center}
All three counts are one. Conversely, in a decomposition covering each
edge once, the unique triangle on $r_i c_j$ determines the symbol at
$(i,j)$ by its third vertex. The other two edge conditions guarantee
that each symbol occurs once per row and column. For example, the
triangle on $r_1c_2$ in the figure recovers $b$ in the top right corner.

In the operation of Section~1.2 the two symbol layers change by
\[
 \Delta X_{\cdot\cdot a}=\begin{pmatrix}-1&1\\1&-1\end{pmatrix},
 \qquad
 \Delta X_{\cdot\cdot b}=\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
Opposite increments at the same position preserve row--column edges.
Zero row and column sums in each matrix preserve all edges incident to
symbols. This is an exchange, and the formal entry $b+c-a$ gives just
one negative triangle, $r_2c_2s_a$.

\emph{In graph terms,} the Jacobson--Matthews theorem connects any
two decompositions of $K_{n,n,n}$ covering every edge once by exchanges
allowing at most one negative triangle of coefficient $-1$ at a time.

\subsection{Contingency tables as triangle decompositions}
For an arbitrary table take $X_{ijk}$ copies of $r_i c_j s_k$.
Only the third vertex varies among triangles containing $r_i c_j$.
Counting all three kinds of edges gives
\[
 \mu_{r_i c_j}=M_{ij},\qquad \mu_{r_i s_k}=P_{ik},\qquad
 \mu_{c_j s_k}=Q_{jk}.
\]
Conversely, counting copies of each triangle recovers a table with the
prescribed margins.

Each basic move is an exchange. For the converse, once one triangle on
the six selected vertices is decremented, the only other triangle on
each of its edges must be incremented. Changing one vertex therefore
reverses the sign. This forces exactly the alternating pattern
$\varepsilon(-1)^{u+v+w}$ of Section~1.1. Triangle coefficients are
cell counts, so the correspondence preserves the deficit at every step.

\emph{In graph terms,} Theorem~\ref{thm:main} gives positive edge
multiplicities on $K_{24,24,36}$ and two decompositions such that
every exchange path between them incurs total deficit at least two
at some step.

\newpage
\subsection{Cameron's extension and its graph interpretation}
What if all edges are covered the same number of times, possibly more
than once? Take three disjoint sets of size $n$. A \emph{block} chooses
one point from each. Form a multiset of blocks in which every pair of
points from distinct sets occurs exactly $\lambda$ times. This is the
case $t=2$, $\mathbf{k}=(1,1,1)$ of Cameron's generalized designs.
The parameter $t$ specifies the size of the subsets whose occurrences
we count, and $\mathbf{k}$ specifies the block composition.

\medskip\noindent\textbf{Cameron's result \cite[Section 5]{design}
(proof sketch).} For every positive integer $\lambda$, any two such
designs on the same point sets can be joined by the following exchanges.
Choose two points per set, remove one copy of each of four of the eight
possible blocks, and add one copy of each of the other four. Each pair
from distinct sets among the six points must lose one occurrence and
gain one. At most one block at a time may have negative multiplicity,
which must then be $-1$.

Replace each block by the triangle on its three points. Each occurrence
of a pair contributes one copy of its edge. Conversely, reading the
vertices in part order recovers the multiset of blocks. Each row--column
edge now gives $\lambda$ symbols counted with repetition, and each symbol
occurs $\lambda$ times in each row and column. Setting $\lambda=1$
recovers Latin squares. Pair preservation is exactly edge preservation,
and the negative block corresponds to a negative triangle.

\emph{In graph terms,} Cameron's result gives single-defect connectivity
on $K_{n,n,n}$ for every common positive edge multiplicity $\lambda$.
Cameron states connectivity for general types as a conjecture. We use
only the sketch for type $(1,1,1)$. For both positive results it suffices
that each nontrivial step of the respective Markov chain is an exchange.
We need no converse assertion about the chain's proposal rules.

\subsection{Single-defect connectivity in the three settings}
Let $\mathcal T$ be the set of triangles of a complete tripartite graph
$G$ and fix edge multiplicities $\mu$. Form a graph whose vertices
are the integer assignments $z$ satisfying
\[
 \sum_{T\in\mathcal T:\,e\subset T}z_T=\mu_e\quad(e\in E(G)),\qquad
 \sum_{T\in\mathcal T}\max(0,-z_T)\le1.
\]
Join two assignments when they differ by one exchange.
Single-defect connectivity means that all nonnegative assignments lie
in the same connected component. Whether every signed assignment can
reach a nonnegative one is a separate question.

The first three rows compare multiplicities on the same graph.
The last row records a related open problem.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Objects & Graph & Edge multiplicities & Single-defect connectivity\\
\midrule
Latin squares & $K_{n,n,n}$ & All one & Yes (Jacobson--Matthews)\\
Type $(1,1,1)$ designs & $K_{n,n,n}$ & Common $\lambda\ge1$ & Yes (Cameron)\\
Three-way tables & $K_{n,n,n}$ & All positive & Can fail ($n=72$, Corollary~1)\\
\midrule
Steiner triple systems & $K_v$ & All one & Open (Cameron, BCC18.9 \cite{bcc})\\
\bottomrule
\end{tabular}
\end{center}
Dropping uniformity in the third row can destroy connectivity.
Cameron's conjecture concerns a chain on unordered triples of a single
vertex set with every pair covered once. Our tripartite counterexample
leaves that conjecture open.

\newpage
\section{Constructing the endpoints}
In Figure~\ref{fig:decomp} each position of a Latin square supplied a
triangle. We now obtain triangles of a complete tripartite graph from
the faces of a triangulated torus (Figure~\ref{fig:torus}).

On $(\Z/6\Z)^2$ split each unit square along its southwest--northeast
diagonal. With indices taken modulo six, the faces are
\begin{align*}
 U_{xy}&=\{(x,y),(x+1,y),(x+1,y+1)\},\\
 L_{xy}&=\{(x,y),(x,y+1),(x+1,y+1)\}.
\end{align*}
Color the vertices $A,B,C$ according to $x+y\bmod 3$. Each class has
12 vertices. Every face has all three colors and every edge meets one
$U$ and one $L$ face.

Three pairwise adjacent vertices form a face. The possible steps are
$\pm(1,0),\pm(0,1),\pm(1,1)$. Every three-step cycle lifts to a closed
walk in the plane since its displacement in either coordinate is at most
three in absolute value and divisible by six. Three such steps can sum
to zero only by taking one diagonal and canceling its components with
one horizontal and one vertical step.
\begin{center}
\refstepcounter{figure}\label{fig:torus}
\begin{tikzpicture}[scale=0.95]
\foreach \x in {0,1,2}{\foreach \y in {0,1}{
  \fill[blue!12] (\x,\y)--++(1,0)--++(0,1)--cycle;
  \draw[black!70] (\x,\y) rectangle ++(1,1);
  \draw[black!70] (\x,\y)--++(1,1);
}}
\node at (1.7,0.28) {$U$}; \node at (1.3,0.71) {$L$};
\foreach \x in {0,1,2,3}{\foreach \y in {0,1,2}{\fill (\x,\y) circle (1.4pt);}}
\end{tikzpicture}\\[-0.2em]
{\small Figure~\thefigure. A patch of the torus. Shaded faces belong to $X$ and white faces to $Y$.}
\end{center}

Put $D=A\sqcup B$. Use separate copies of $D$ for the rows and columns.
The third part consists of 12 original layers $k\in C$ and 24 auxiliary
layers $s_d$ indexed by $d\in D$. The following cells of $X$ and $Y$
have value one. All remaining cells have value zero.
\begin{enumerate}
\item In both tables use every diagonal cell $(u,u)$ in every layer.
\item Write each face in color order $(a,b,k)$. In the original layers
use the $U$ faces for $X$ and the $L$ faces for $Y$.
\item In layer $s_d$ use every off-diagonal cell $(d,v)$ of row $d$
in both tables.
\end{enumerate}
Each torus edge meets one face of each type, so rule 2 contributes the
same margins in both tables. Diagonal cells cover all row--layer and
column--layer edges. Every row--column pair $(u,v)$ is covered in layer
$s_u$. Thus all margins are positive. The row--column pair $(u,u)$ is
covered in all 36 layers, whereas the pair $(u,s_u)$ is covered in all
24 columns. Each endpoint contains $24\cdot36+24\cdot23+36=1452$
triangles.

\newpage
\section{How the deficit controls sums on adjacent faces}
Write $\sim$ for torus adjacency. Define a cost on ordered pairs in $D$
by $f(u,u)=0$ and $f(a,b)=1$ when $a\in A$, $b\in B$ and $a\sim b$.
All remaining pairs have cost two. In an original layer $k$ set
\[
 p_k(a)=\mathbf1_{a\sim k},\qquad p_k(b)=1-\mathbf1_{b\sim k}
 \qquad(a\in A,\ b\in B).
\]
In an auxiliary layer set $p_{s_d}(v)=-f(d,v)$. Give each cell the weight
\[
 w(u,v,t)=f(u,v)-p_t(u)+p_t(v).
\]
These weights are integers between zero and four. Their zero set is
exactly the union of the supports of $X$ and $Y$. To see this, in an
original layer an off-diagonal cell has weight zero precisely when
$f(u,v)=1$ and $p_k(u)-p_k(v)=1$. The three vertices are then pairwise
adjacent and hence form a face. Conversely every face gives such a cell.
In layer $s_d$ the weight is $f(u,v)+f(d,u)-f(d,v)$. It vanishes for
$u=v$ or $u=d$, and is positive for $v=d\ne u$. If all three vertices
are distinct, the two steps $d\to u\to v$ cannot both cost one since
all unit-cost steps go from $A$ to $B$. The first two terms therefore
sum to at least three.

Each of the three terms of $w$ depends on just two indices, so
$\sum_q w(q)Z_q$ is determined by the margins. It vanishes at the
endpoints and hence throughout any path. Writing
$Z_q^\pm=\max(0,\pm Z_q)$ gives
\[
 \sum_{w(q)>0} Z_q^+
 \le\sum_q w(q)Z_q^+=\sum_q w(q)Z_q^-\le4\dd(Z).
\]
Adding the negative mass yields
\begin{equation}\label{eq:mass}
 \sum_{q:w(q)>0}\abs{Z_q}\le5\dd(Z).
\end{equation}

Let $R_t(u)$ and $C_t(v)$ denote the row and column sums in layer $t$,
and let $M(u,v)$ be the sum over layers at $(u,v)$. For each torus
edge $e$ define a linear form by
\[
\begin{array}{ll}
 e=\{a,k\}: & \ell_e=R_k(a)-C_k(a),\\
 e=\{b,k\}: & \ell_e=C_k(b)-R_k(b),\\
 e=\{a,b\}: & \ell_e=M(a,b)-C_{s_a}(b)+R_{s_a}(b).
\end{array}
\]
Among the zero-weight cells, $\ell_e$ has coefficient one on the two
face cells incident to $e$ and zero elsewhere. Diagonal terms cancel
between rows and columns. In the third form the first two terms cancel
at $(a,b,s_a)$. Since each form depends only on margins, every table
$Z$ with these margins satisfies $\ell_e(Z)=\ell_e(X)=1$.

For any positive-weight cell, the sum over all edges of the absolute
values of its coefficients is at most two. In an original layer a cell
$(u,v,k)$ receives at most one row term and one column term. If it also
occurs in $M(a,b)$, then $(u,v)=(a,b)$ and $a\sim b$. Both a row and
a column term would require $a\sim k\sim b$, making the cell a face
of weight zero. In an auxiliary layer there is at most one correction
of each kind. A cell in $M(a,b)$ has its row in $A$, so cannot receive
a row correction indexed by a vertex in $B$.

Write $Z_F$ for the entry corresponding to face $F$. Removing the
two incident face terms from each $\ell_e$ leaves only positive-weight
cells. The triangle inequality and \eqref{eq:mass} now give
\begin{equation}\label{eq:edge}
 \sum_e\left|\sum_{F\supset e}Z_F-1\right|\le10\dd(Z).
\end{equation}

\newpage
\section{The boundary of the flipped faces}
Let $\Om(Z)$ consist of the $U$ faces with $Z_F\le0$ and the $L$ faces
with $Z_F\ge1$. A torus edge lies in $\partial\Om$ if exactly one of
its incident faces lies in $\Om$. If only the $U$ face belongs, both
entries are at most zero. If only the $L$ face belongs, both are at
least one. In either case their sum differs from one by at least one.
Thus \eqref{eq:edge} gives
\begin{equation}\label{eq:upper}
 \abs{\partial\Om(Z)}\le10\dd(Z).
\end{equation}

Initially $\Om$ is empty and finally it contains all 72 faces. A move
changes at most eight entries. At the first step with $\abs{\Om}\ge32$
we therefore have $32\le\abs{\Om}\le39$. Each side has at least 32 faces.

In the dual graph the neighbors of $U_{xy}$ are $L_{xy},L_{x+1,y}$
and $L_{x,y-1}$. Choose two of these three edge types and follow them
alternately. Up to orientation the two-step displacements between
$U$ faces are $(1,0),(0,1),(1,1)$. Each has order six, so each choice
partitions the 72 faces into six cycles of length twelve. Each dual
edge occurs in exactly two families. On the $U$ faces the three
families are lines of constant $y,x,x-y$, respectively. On the $L$
faces they are translates of these lines. Specifying any two of the
three quantities determines both coordinates uniquely modulo six.
Thus two cycles from distinct families meet in exactly one $U$ face
and one $L$ face.

Let $h_0,h_1,h_2$ count the cycles in each family meeting both sides.
Each such mixed cycle crosses the boundary at least twice. Counting
each edge twice gives $\abs{\partial\Om}\ge h_0+h_1+h_2$.
If one cycle lies entirely inside and another entirely outside, they
are disjoint and hence belong to the same family. Every cycle of the
other two families meets both, giving twelve mixed cycles.

Otherwise one side contains no entire cycle. Every cycle through a
face of that side is mixed. Counting those faces by intersections of
cycles from any two distinct families $i,j$ gives $32\le2h_i h_j$.
Consequently $h_i+h_j\ge2\sqrt{h_i h_j}\ge8$. Adding the three
inequalities gives $h_0+h_1+h_2\ge12$. In both cases, at the same step,
\[
 12\le\abs{\partial\Om(Z)}\le10\dd(Z).
\]
Integrality forces $\dd(Z)\ge2$, proving Theorem~\ref{thm:main}.
\hfill$\square$

\newpage
\subsection*{Equal part sizes}
\begin{corollary}
There are two decompositions of $K_{72,72,72}$ with the same positive
edge multiplicities, including both 72 and 2, such that every sequence
of exchanges between them incurs total deficit at least two.
\end{corollary}
\begin{proof}
First replace $X,Y$ by $hX,hY$ for any positive integer $h$. The
weighted sum remains zero, and the common value of $\ell_e$ becomes
$h$. Use thresholds $Z_F\le0$ on $U$ and $Z_F\ge h$ on $L$. On a
boundary edge the face sum is at most $h-1$ or at least $h+1$. The
positive-weight coefficients are unchanged, so \eqref{eq:edge} holds
with $h$ in place of one inside the absolute value. The number of flipped
faces still goes from zero to 72. The same argument forces a deficit
of at least two for every $h$.

Now replace every cell of $X,Y$ by a constant $3\times3\times2$
block. This gives two $72\times72\times72$ tables. Edge multiplicities
are multiplied by two or three according to the remaining axis.
Diagonal row--column pairs have multiplicity 72. An off-diagonal pair
of distinct vertices of $A$ occurs on no original face and now has
multiplicity two.

Summing each block maps the endpoints to $18X,18Y$. If the two chosen
indices on any axis project to the same original index, the increments
cancel. Otherwise the projected move is basic. Deleting zero steps gives
a path to which the case $h=18$ applies. Since
$\max(0,-\sum z)\le\sum\max(0,-z)$, projection cannot increase total
deficit. The lower bound therefore holds before projection as well.
\end{proof}

\section{Formal verification}
The earlier period-twelve construction used two directions. Counting
three directions gives the same boundary lower bound of twelve at
period six. We verified the following theorems in Lean 4.19.0.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Lean declaration & Statement\\
\midrule
\code{counterexample_at_6} & Table counterexample\\
\code{positive_nonuniform_counterexample_small} & Graph counterexample\\
\code{not_always_singleDefectConnected_small} & Failure of the universal claim\\
\bottomrule
\end{tabular}
\end{center}
The verification covers the $24\times24\times36$ endpoints and the
lower bound for all paths. It checks the residual coefficients for
108 edges across all 20,736 cells, cycle intersections and edge
multiplicities. Section~4 gives the proofs for integer multiples and
equal parts of size 72. We claim neither minimal dimensions nor the
existence of a path whose maximum deficit is exactly two.

\medskip\noindent
\href{https://github.com/satoof2/positive-tripartite-counterexample}{GitHub repository}\quad
\href{https://github.com/satoof2/positive-tripartite-counterexample/blob/ff5c674e9c3f7da8120b28a291ee0e37c48a05d5/README.md\#L92-L113}{Lean build instructions}\quad
\href{https://github.com/satoof2/positive-tripartite-counterexample/blob/main/lean/V014SmallAudit.lean}{Theorem and axiom checks}

\newpage
\section{Implications for sampler design}
\subsection*{Why use basic moves?}
Vectorize a table as $x$ and let the integer matrix $A$ compute its
margins. Given observed margins $b$, the candidate set, called the
\emph{fiber}, is $\mathcal F_b=\{x\in\Z_{\ge0}^{IJK}:Ax=b\}$.
If a table is unreachable from the starting state, a single chain
started there cannot sample a distribution assigning positive mass
to that table.

A Markov basis is a finite set of moves connecting every fiber while
maintaining nonnegativity. For three-way tables the required moves
can become complicated as dimensions grow \cite[Section 3]{update}.
Basic moves always update eight cells. How much must we enlarge the
intermediate state space to retain this simplicity?

\subsection*{Depth of negativity and number of negative cells}
Almendra-Hern\'andez, De Loera and Petrovi\'c \cite[Theorem 4.3]{update}
show that for general constraints the required depth of negativity
has no uniform bound, even if integer combinations of the moves
represent every difference of solutions. For each positive integer $N$
there are a matrix $A$ with $\|A\|_1=4$ and moves spanning
$\ker_{\Z}A$ over the integers such that no entrywise lower bound
$-q$ with $0\le q<N$ suffices to connect the nonnegative endpoints
in every fiber. Both the matrix and the moves can vary with $N$.

For three-way tables with fixed two-way margins, Yoshida and Barnhill
\cite[Proposition 11]{yb} considered the lower bound $-1$ for
$3\times4\times K$ tables. Their Conjecture~14 and Problem~5.1 of
\cite{update} ask about larger families of dimensions. A different
question is how many cells need to be negative at once. For the two
tables in Theorem~\ref{thm:main}, the accompanying Lean proof
\code{endpoint_reachable} establishes that a path keeping every entry
at least $-1$ exists.

\medskip\noindent\textbf{Every such path must have at least two
entries equal to $-1$ at the same time.} Under this entrywise bound
the total deficit is exactly the number of negative cells.

\subsection*{Proposals that target a defect}
Choose an unordered pair of distinct indices uniformly and independently
on each axis, and an independent fair sign. The probability that the
proposed move adds one to a specified negative cell is
\[
 \frac2I\frac2J\frac2K\frac12=\frac4{IJK}.
\]
For the dimensions in Theorem~\ref{thm:main}, this is $1/5184$.
Fixing the negative cell, choosing the other three indices and setting
the sign accordingly always proposes a repair at that cell. Other
entries may become negative, so this calculation does not give the
probability of returning to a nonnegative table.

Positive margins alone cannot guarantee that a basic-move sampler
restricted to a single defect can reach every table. Changing proposal
probabilities cannot create a missing path. Even when connectivity
holds, transitions must give the intended distribution on visits to
nonnegative tables. Connectivity alone gives no estimate of return
times or mixing rates.

\newpage
\subsection*{Related questions}
Cameron's problem BCC18.9 \cite{bcc} concerns Steiner triple systems,
which cover each edge of a complete graph on a single labeled point
set exactly once. Our tripartite example with unequal multiplicities
leaves that question open. Kahle, Rauh and Sullivant \cite{krs}
studied connectivity of nonnegative tables under quadratic moves
arising from conditional independence. Despite positive margins, some
cells in our example vanish in every nonnegative realization by
Section~3. Our argument leaves open the case of margins admitting
a strictly positive real table.

\end{document}